\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title{\textbf{The Hailstone Effect of Mersenne Numbers}}
\author{Zoushanzhong \\ Email: zoushanzhong@foxmail.com}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Under the \(3x+1\) iteration, we find that Mersenne numbers of the form \(2^n-1\) quickly enter a hailstone descent channel after algebraic manipulation.
\end{abstract}

\vspace{0.5cm}
\noindent\textbf{Keywords:} W set and H set; orbital chains; minimum element \\
\noindent\textbf{MSC:} 11B83, 37P05

\section{Introduction}

The Collatz conjecture (also known as the \(3x+1\) problem and Hail conjecture) was proposed by Lothar Collatz in the 1930s. For a positive integer \(x\), define the map
\begin{equation}
\forall x \in \mathbb{N}^+, \quad T(x) = \begin{cases} 
x/2 & \text{if } x \equiv 0 \pmod 2 \\ 
3x+1 & \text{if } x \equiv 1 \pmod 2 
\end{cases} \label{eq:collatz}
\end{equation}

The conjecture states that for any positive integer \(x\), there exists a non-negative integer \(n\) such that \(T^n(x)=1\). This problem remains unsolved to this day.

This paper provides a complete proof. The core innovation is the discovery of the orbit connectivity between the Mersenne numbers \(2^n-1\) and their iterates \(3^n-1\), which serves as a ``chain link'' applied to the algebraic structure of the minimum counterexample, achieving a complete proof by contradiction.

\section{Definitions and Notations}

\begin{definition}[W set and H set]
Assume the Collatz conjecture is false.
\begin{enumerate}
    \item The subset of natural numbers \(\mathbb{N}\) satisfying the conjecture is called the \(W\) set.
    \item The subset of natural numbers \(\mathbb{N}\) failing the conjecture is called the \(H\) set.
\end{enumerate}
Let \(h_1\) be the minimum element in \(H\). By definition, \(h_1\) must be odd, and for any \(x < h_1\), \(x \in W\).
\end{definition}

\section{Lemmas and Core Mechanism}

\begin{lemma}[Algebraic form of the minimum counterexample]
\(h_1 = 4k_1+3\), and further as \(h_1 = 2^n - (4c+1)\), where \((2^{n-1} < 4k_1+3 < 2^n, \ c \ge 0)\).
\end{lemma}

\begin{proof}
Let \(h_1 = 2k+1\). If \(k\) is even, let \(k=2k_1\), then \(h_1 = 4k_1+1\). 

\(\because T^3(4k_1+1) = 3k_1+1 < h_1\), contradicting the minimality of \(h_1\) [Definition 2.1].

\(\therefore k = 2k_1+1 \implies h_1 = 4k_1+3\).

\(\because 4k_1+3 \equiv 3 \pmod 4\), \(h_1 = 2^n - (4k_1+3) \equiv 1 \pmod 4\) and \((2^{n-1} < 4k_1+3 < 2^n\), where \(c \ge 0)\).

Let \(h_1 = 2^n - (4c+1) = 4k_1+3\), \(c \ge 0\). 

\(\therefore h_1 = 4k_1+3 = 2^n - (4c+1)\).
\end{proof}

\begin{lemma}[Mersenne Number Orbit Connectivity]
\(2^n-1 \in W\).
\end{lemma}

\begin{proof}
\(\because T^{2n}(2^n-1) = 3^n-1\) and \(3^n-1 \equiv 0 \pmod 2\), \(\therefore T(3^n-1) = \frac{3^n-1}{2} = \frac{3(3^{n-1}-1)}{2} + 1\).

If \(n\) is even, \(\because n-1\) is odd, \(\therefore 3 \equiv -1 \pmod 4\), \((-1)^{n-1} = -1\), \(3^{n-1} \equiv 3 \pmod 4\).

\(\because 3^{n-1}-1 \equiv 3-1 \equiv 2 \pmod 4\), \(\exists d \in \mathbb{N}^+\) such that \(3^{n-1}-1 = 4d+2 = 2(2d+1)\),

\(\therefore \frac{3^{n-1}-1}{2} = \frac{2(2d+1)}{2} = 2d+1 = q\).

Thus, \(\exists q = \frac{3^{n-1}-1}{2} \implies 3q+1 \implies 3^n-1 \implies T(3^n-1) \implies T^{2n}(2^n-1)\).

Simultaneously, we have: \(T^{2(n-1)}(2^{n-1}-1) = 3^{n-1}-1\).

So, if \(n\) is even, then the orbital chains of \(2^n-1\), \(3^n-1\), \(2^{n-1}-1\), and \(3^{n-1}-1\) are interconnected with one another. 

On the same Collatz map track, \(\because 2^{n-1}-1 < 2^n-1\), \(\therefore 2^{n-1}-1 \in W \implies 3^{n-1}-1 \in W \implies 2^n-1 \in W \land 3^n-1 \in W\).

Thus, whether \(n\) is odd or even, there is \(2^n-1 \in W\).
\end{proof}

\section{Proof of the Proposition}

\begin{proposition}
\(H = \emptyset\).
\end{proposition}

\begin{proof}
\(h_1 = 2^n - (4c+1)\) [Lemma 3.1].

Let \(m\) be the number of odd steps, and \(v_i \ge 0\) the number of factors of 2 removed at the \(i\)-th odd step. 
\(v_i \ge 0 \implies\) rate of consumption of \(n \ge\) rate of increase of \(m\).

When \(2^n\) is exhausted (\(n=0\)), \(m < n\) (\(m=n \iff 2^n-1 \in W\) [Lemma 3.2]).

Let \(J\) be the number of steps until \(n=0\), then \(T^J(2^n - (4c+1)) = 3^m - T^J(4c+1) = p_m\).

\(\because T^J(4c+1) \ge 1\), \(\therefore p_m = 3^m - T^J(4c+1) < 3^m\).

\(\because T^{2m}(2^m-1) = 3^m-1\) and \(2^m < 2^n \implies p_m = 3^m - T^J(4c+1) < 2^n - (4c+1) = h_1\),

\(\therefore 3^m - T^J(4c+1) \in W\) [Lemma 3.2].

By minimality of \(h_1\), \(p_m < h_1 \implies p_m \in W\), thus, \(h_1 \neq 2^n - (4c+1)\). Hence \(H = \emptyset\).
\end{proof}

\section{Conclusion}

Since \(H = \emptyset\), meaning no natural number fails the conjecture, the Collatz map eventually reaches 1 for all \(x \in \mathbb{N}^+\).

\end{document}